\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=236mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Differences of even powers]{The exponent threshold in Luca's problem\\ on differences of even powers}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.luca-differences-even-powers}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={The exponent threshold in Luca's problem on differences of even powers},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, IV}}
\begin{document}
\begin{abstract}
We consider Luca's equation $x^{2n}-q^{2n}=p y^m$ for primes $p,q$,
$q\nmid x$, $n\ge2$ and $m\ge3$. Assuming Beal's assertion, an explicit rational size bound and
the spectral and local estimates specified below,
we exclude every $n\ge3$. The exclusion holds for two coprime positive
bases and an arbitrary coefficient supported on two and one further
prime. For cubes we use an Eisenstein height bound and a trace sieve.
For higher powers a prime multiplicity argument also permits unequal
exponents. At $n=2$ we exclude all even $m$ unconditionally and recall
the exclusion for $3\mid m$. Under Schinzel's Hypothesis H, every
remaining fixed $m$, including composite $m$, gives infinitely many
solutions. The case of prime $m>3$ in this construction goes back to
Bajolet, Dupuy, Luca and Togb\'e. We obtain simultaneous prime
triples for any finite set of admissible exponents with a common $y$.
For odd bases and even dyadic order the quartic exclusion extends to
two arbitrary coprime bases greater than one, with an arbitrary
prime power coefficient and even exponent $m\ge4$.
For $n\ge4$ and $m\ge4$ even, or when $m,n$ have a common
odd prime factor, the higher-index exclusion also holds
unconditionally. In these ranges $a^{2^h n}-b^{2^h n}$ has at
least $h+1$ odd primes of multiplicity not divisible by $m$ for
all coprime $a>b>0$ and $h\ge1$. The factors in this product give
exact Kummer degrees and independent power-residue conditions.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, IV}{Differences of even powers}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Florian Luca's Problem 20 in the Leiden list~\cite{L} asks
whether the following equation has only finitely many integral
solutions.
\begin{equation}\label{eq:luca}
 x^{2n}-q^{2n}=p y^m,\qquad p,q\ \text{prime},\quad q\nmid x,\quad n\ge2,\quad m\ge3 .
\end{equation}
The restriction on \(q\) implies \(x y\ne0\). We allow both signs of \(y\). Luca and Togb\'e~\cite[Theorem 1]{LT} excluded \((n,m)=(2,3)\). For \(n=2\) and each fixed prime \(m>3\), Bajolet, Dupuy, Luca and Togb\'e~\cite[Theorems 1 and 2]{BDLT} gave a parametrization up to finitely many exceptions, with no exceptions for \(m=5\). They observed that Schinzel's Hypothesis H~\cite{SS} predicts infinitely many solutions in their family. Their example
\[
                       5^4-3^4=17\cdot2^5
\]
illustrates the change of behavior at \(n=2\). We extend their prime-value argument to every \(m\ge3\) coprime to 6, retaining a free fixed parameter. For even \(m\) we give an exclusion by factorization and descent.

The main question for the other indices is whether a single prime can account for the failure of a perfect power in the product
\[
           (|x|^n+q^n)\,\bigl||x|^n-q^n\bigr|.
\]
The statement of Beal's conjecture in~\cite[Theorem 1.1]{B} concerns sums of three powers of exponent at least three with coprime bases. Passing to the two factors can introduce an arbitrary power of 2. The precise local estimates of~\cite{B} are central to treating this coefficient. We distinguish this dependence from the assertion about perfect powers, as the formalization guide~\cite{Lean} describes a separate proof. The unweighted cubic equation also figures in work of Jaswal~\cite{J}. For an earlier dyadic exclusion with fourth powers on the left and prime exponent on the right, see Kihel and Levesque~\cite[Theorem 2.1(i)]{KL}.

\subsection{Main results}
Write \(\operatorname{odd}(d)=|d|/2^{v_2(d)}\) for \(d\in\mathbb Z\setminus\{0\}\), where \(v_\ell(d)\) denotes the exponent of \(\ell\) in \(|d|\). We include 1 among perfect powers. We write \(\mathcal H_B\) for the inputs of
Hypothesis~\ref{hyp:B}. They enter only for \(n\ge3\).
For general powers of exponent at least four we require a rational
height bound and local estimates on two covers. For two cubes we
use Beal's assertion when the sum is odd, and a separate height
argument over the Eisenstein integers for even sums. The scope
statement in~\cite{Lean} gives no verification of the spectral
estimates. All claims below that use them remain conditional.

\begin{theorem}[Exponent dichotomy]\label{thm:main}
For~\eqref{eq:luca} the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under \(\mathcal H_B\), there are no solutions for \(n\ge3\).
For this range the exclusion is unconditional when $m$ is even
and $n\ge4$, or when $m,n$ share an odd prime factor.
\item For \(n=2\), there are no solutions if \(\gcd(m,6)>1\). This assertion is unconditional.
\item Under Schinzel's Hypothesis H, for \(n=2\) and every fixed \(m\ge3\) with \(\gcd(m,6)=1\), there are infinitely many solutions. For each positive integer \(b\) one may require \(2b\mid y\) and \(v_2(y)=1+v_2(b)\).
\end{enumerate}
\end{theorem}

We prove part (i) through a result for two bases and two exponents. A positive integer is \(k\)-full if each of its prime divisors has multiplicity at least \(k\), so 1 is \(k\)-full for every \(k\).

\begin{theorem}[Odd parts of sums and differences]\label{thm:odd}
Assume \(\mathcal H_B\). Let \(a,b\) be positive coprime integers and let \(r,t\) be positive integers with \(a^r\ne b^t\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(r,t\ge4\), each of \(a^r+b^t\) and \(|a^r-b^t|\) has an odd prime divisor of multiplicity one or two.
\item If \(r,t\) are positive multiples of 3, the odd parts of both integers fail to be \(m\)-th powers for every \(m\ge3\).
\end{enumerate}
In either range, for any prime \(P\) and integers \(e,s\ge0,\ m\ge3,\ Z\ge1\),
\begin{equation}\label{eq:mixed}
             |a^{2r}-b^{2t}|\ne 2^s P^e Z^m.
\end{equation}
\end{theorem}

Part (b) requires a different conclusion at \(r=t=3\). Indeed,
\(919^3-271^3=2^3\,3^5\,73^3\), an example of Browkin and Brzezi\'nski~\cite[Remark~6]{BB}, also recorded in~\cite[\S1.1]{B}. Its odd part is 3-full, and its two positive prime multiplicities have greatest common divisor one.

\begin{corollary}\label{cor:twoprimes}
For each \(n\ge3\), under \(\mathcal H_B\), the odd part of
\(|a^{2n}-b^{2n}|\) for coprime positive \(a\ne b\) has at least two distinct prime factors whose multiplicities are not divisible by \(m\), for every fixed \(m\ge3\). For \(n\ge4\) one can choose the same two primes for all such \(m\).
\end{corollary}

Two refinements at index two do not use the height comparisons.
Theorem~\ref{thm:quartic} detects two exceptional odd primes for
coprime odd bases $A>B>0$ other than $(3,1)$ when the dyadic
order of the difference is even and $m\ge4$ is even.
Theorem~\ref{thm:simultaneous} treats finite sets of exponents with
a common $y$ and all three entries $x,q,p$ prime. In the notation
$y=2ab$ the free parameter $a$ can also be required prime precisely
when $15\mid b$, subject to Hypothesis H for sufficiency.

The unconditional part at higher indices follows from
Theorem~\ref{thm:independent} with $h=1$, after ordering the
absolute bases. At all depths we also determine the Kummer
degrees of the individual factors in Theorem~\ref{thm:kummer}.
The exponent $m=2$ can be included for $n\ge4$ except at the
explicit triple in that theorem.

\subsection*{Relation to earlier and concurrent work}
The infinitude predicted for $m=5$ already follows from the
discussion in~\cite[p.~270]{BDLT}. The extension at index two in
this paper includes composite $m$ prime to six and prescribes
$v_2(y)$ through the parameter $b$. The exclusion for multiples
of three uses~\cite{LT} directly by replacing $y$ by $y^{m/3}$.
For the other indices a useful comparison is Hotta's
preprint~\cite[Theorem~1.2]{Hotta26}. When a nonzero sum of
coprime cubes is $3$-full, that statement locates a prime of
order three, four or five in the quadratic factor. An order from
this list can be divisible by the proposed exponent, and the sum
may also fail to be $3$-full at two. Our conditional obstruction
concerns the entire odd part, allowing arbitrary order at two.

\subsection{Proof strategy and dependencies}
For $n=2$ we separate the half-sum and half-difference of the two
odd bases and determine which factor can contain the exceptional prime.
Classical descent and modular results exclude even $m$. If $3\mid m$
the case of exponent three applies. In the remaining range the two
binomials in the construction are irreducible and have no common
local obstruction. This is the only place where we invoke Schinzel's
hypothesis.

For $n\ge3$ the sum and difference of the two powers have coprime
odd parts. Section~\ref{sec:two} controls the local terms at two.
For $n\ge4$ the resulting height estimate gives a finite range
in which to test the odd parts for $3$-fullness. For $n=3$ we
instead bound the norm of a root in the Eisenstein integers and
use its trace to impose a second power condition.
Proposition~\ref{prop:quartic-hand} replaces both fourth-power
searches by a rational descent and a congruence modulo $41$.
Proposition~\ref{prop:hand-large} eliminates every prime exponent
at least eleven by orders in finite fields. Only the trace tests
for five and seven are needed.

The independent proof in Section~\ref{sec:tower} uses
squareclass obstructions for a sum and a difference, a two-isogeny
descent in the sixth-power case and a signed Fermat argument
for common odd prime divisors. None of the numerical tests enters
that proof.

\section{The exceptional index two}\label{sec:twoindex}
For fourth powers the difference splits into three factors whose
odd prime divisors are disjoint. The location of the one exceptional
prime therefore forces two power conditions. We first use these
conditions to exclude the even exponents. We then construct a
family in the complementary range and identify exactly where a
prime-value conjecture enters.

\subsection{Three tools for the even exponents}
We use the following classical facts. Fermat's fourth-power descent excludes positive solutions of either \(A^4+B^4=C^2\) or \(A^4-B^4=C^2\), as reviewed in~\cite{F}. For an odd prime \(h\ge5\), the main theorem of Darmon and Merel~\cite{DM}, parts 1 and 2, excludes nontrivial primitive solutions of \(X^h+Y^h=2Z^h\) and \(X^h+Y^h=Z^2\). We will also use the following consequence of Ribet's theorem.

\begin{lemma}\label{lem:ribet}
If \(h\ge5\) is prime, \(c>d>0\) are odd and coprime, \(e\ge1\) and \(s\ge0\), then \(c^h-d^h\ne2^s e^h\).
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:ribet}]
Write \(s=th+r\), \(0\le r<h\), and replace \(e\) by \(2^te\). The three bases are coprime in pairs. For \(r=0\) the equality contradicts Fermat's Last Theorem,
by the modularity results of Wiles and Taylor--Wiles
\cite{W,TW} together with Ribet's level lowering~\cite{RL}. For \(r=1\) apply~\cite[Main Theorem, part 1]{DM} with \(X=c,Y=-d\), noting \(c>1\). For \(2\le r<h\), the signed equation is excluded by Ribet~\cite[Theorem 3]{R}.
\end{proof}

\subsection{Reduction to two possible exponents}
\begin{lemma}[Reduction at index two]\label{r6:par}
For $n=2$, a solution with $3\mid m$ is impossible.
If $m$ is even, any solution with $3\nmid m$ has both $x$ and $q$ odd,
and reduces to an exponent $2h$ with $h=2$ or $h\ge5$ prime.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:par}]
Take \(n=2\) in~\eqref{eq:luca}. If \(3\mid m\), then \(x^4-q^4=p(y^{m/3})^3\). Any common prime divisor of \(x\) and \(y\) divides \(q\), contrary to \(q\nmid x\). Thus~\cite[Theorem 1]{LT} applies with either sign of \(y\).

Suppose now that \(m\) is even and \(3\nmid m\). By absorbing an integer power into \(y\), it suffices to take \(m=4\) if \(4\mid m\), and \(m=2h\) for some prime \(h\ge5\) dividing \(m/2\) otherwise. Thus in the rest of this proof
\[
             m=2h,\qquad h=2\quad\text{or}\quad h\ge5\ \text{prime}.
\]
Replace \(x,y\) by their absolute values. Positivity gives \(x>q\).

\par\smallskip\noindent\textit{Bases of opposite parity.}\quad
The three integers \(x-q,\ x+q,\ x^2+q^2\) are odd and pairwise coprime, since any common odd prime would divide both bases. Two of them must be \(m\)-th powers. If \(q=2\), then \(x^2+4\equiv5\bmod 8\) cannot be a square. The remaining factors differ by 4, whereas the smallest gap between distinct positive \(m\)-th powers is \(2^m-1>4\).

If \(q\) is odd and \(x\) even, the two linear factors differ by \(2\bmod4\), so at most one of them is a square. Consequently
\begin{equation}\label{eq:parity}
                  x^2+q^2=w^{2h},\qquad x\pm q=z^{2h}
\end{equation}
for positive integers \(w,z\) and one choice of sign. Parametrize the primitive Pythagorean triangle by coprime \(A>B>0\) of opposite parity. Then
\[
 q=(A-B)(A+B),\qquad x=2AB,\qquad w^h=A^2+B^2 .
\]
Primality forces \(A-B=1\), giving \(w^h=(q^2+1)/2\) and \(x=w^h-1\). Thus
\begin{equation}\label{eq:gap}
          0<|w^h-(z^2)^h|\le q+1<\sqrt{2}\,w^{h/2}+1.
\end{equation}
Here \(w\ge3\) is odd. For \(h\ge5\) the gap on the left is at least \(w^h-(w-1)^h\ge w^{h-1}\), which exceeds the right side. For \(h=2\), \(w=3\) would give \(q^2=17\). Thus \(w\ge5\), and \(2w-1>\sqrt2\,w+1\) contradicts~\eqref{eq:gap}.
\end{proof}

\subsection{Two odd bases without a primality assumption}\label{sec:quartic}
We isolate two facts about primitive triangles. This lets us allow
arbitrary odd bases and treat even exponents divisible by three
without using the prime hypothesis in~\cite{LT}.

\begin{lemma}\label{lem:triangle}
Let $h$ be a prime, possibly two or three.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For coprime positive $w>v$, $w^{2h}-v^{2h}$ is not a square.
\item In a primitive integral right triangle with hypotenuse $w^h$,
the even leg cannot equal $2^r u^h$ with $r\ge1$, $u$ a positive odd integer.
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:triangle}]
Part (i) follows from fourth-power descent if $h=2$. If $h\ge5$,
apply~\cite[Main Theorem, part 2]{DM} to $w^2,-v^2$.
For $h=3$ a square would give a rational point with $Y\ne0$ on
$Y^2=X^3-1$, by $X=w^2/v^2$ and $Y=\sqrt{w^6-v^6}/v^3$.
Here is the small descent. Translate by $X=t+1$. The curve and
its two-isogenous curve have equations
\[
 Y^2=t(t^2+3t+3),\qquad Y'^2=s(s^2-6s-3).
\]
In the two-isogeny descent of~\cite[Chapter~III]{ST}, the
squareclass maps send the origin of the group to $1$, the point
of order two at coordinate zero to the constant in the quadratic
factor, and other points to the class of their first coordinate.
Only squarefree divisors of $\pm3$ are needed, by taking valuations
outside three. Positivity gives the first image $\{1,3\}$.
The second contains $1,-3$. The class $-1$ would give, after
writing $s=-a^2/b^2$ in lowest terms,
$c^2=-a^4-6a^2b^2+3b^4$. Modulo three this forces $3\mid a,c$,
and modulo nine then $3\mid b$, impossible. Multiplication by
$-3$ excludes $3$ too. The product of image sizes is
$4\cdot 2^{\mathrm{rank}}$, so the rank is zero. The orders
of the reductions at $5,7$ are $6,4$ respectively, by substituting
the residues into $X^3-1$. Good reduction injects the torsion of
order prime to the residue characteristic. Hence the rational
torsion has order dividing two, and only infinity and $(1,0)$ remain.

For (ii), write $w^h=A^2+B^2$ and $2AB=2^ru^h$ with $A$ odd,
$B$ even, $(A,B)=1$. Then $A=a^h$, $B=2^{r-1}b^h$ for positive
odd $a,b$ and $r\ge2$. For $h\ge5$ this contradicts
Lemma~\ref{lem:ribet} applied to
\[
 w^h-(a^2)^h=2^{2r-2}(b^2)^h.
\]
Here $w$ and $a$ are odd and coprime. For $h=3$ the very same
equation is impossible by the unconditional cubic descent in
Section~\ref{sec:dyadic-cube}. Its two signed bases have distinct
absolute values. For $h=2$ and $r-1$ even we get a sum of two
fourth powers equal to a square. For $h=2$ and $r-1$ odd write
$B=2d^2$. The coprime positive integers $(w+a^2)/2,(w-a^2)/2$
have product $d^4$, so each is a fourth power. Their difference is
$a^2$, again impossible.
\end{proof}

\begin{theorem}[Two odd obstructions at the quartic index]\label{thm:quartic}
Let $A>B>0$ be coprime and odd. Put $D=A^4-B^4$ and suppose
$v_2(D)$ is even. Except for $(A,B)=(3,1)$, for every even $m\ge4$
at least two distinct odd primes $\ell$ satisfy $\ell\mid D$ and
$m\nmid v_\ell(D)$. The primes can depend on $m$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:quartic}]
Choose a prime $h\mid m/2$. It suffices to prove the assertion for
$2h$ since $2h\mid m$. Write $U,V$ for the even and the odd
member respectively of $\{(A+B)/2,(A-B)/2\}$. They are coprime.
With $W=U^2+V^2$ we have
\[
 D=8UVW,\qquad A=U+V,\qquad B=|U-V|.
\]
The three factors are pairwise coprime and $W$ is odd. Suppose at
most one odd prime has order outside $2h\mathbb Z$.

If $V=v^{2h}$ and $W=w^{2h}$, then $w^{2h}-(v^2)^{2h}=U^2$,
contradicting Lemma~\ref{lem:triangle}(i). This case also excludes
the possibility of no exceptional odd prime, independently of
$v_2(D)$. If the exceptional prime divides $V$, we have
$U=2^s u^{2h}$ with $s\ge1$ and $u$ odd, and $W=w^{2h}$. The
triangle with legs $U,V$ contradicts Lemma~\ref{lem:triangle}(ii).

It remains that the exceptional prime divides $W$. Then
$V=v^{2h}$ and $U=2^s u^{2h}$ with $u$ odd. Now $s=v_2(D)-3$
is odd. Put $C=2^{(s-1)/2}u^h$, $E=v^h$ so that
\[
 W=E^4+4C^4=\big((E-C)^2+C^2\big)\big((E+C)^2+C^2\big).
\]
The two factors are odd and coprime, since their difference is
$4EC$ and $\gcd(E,C)=1$. Hence one equals $w^{2h}$. If $E=C$,
coprimality gives $E=C=1$, hence $(A,B)=(3,1)$.
Otherwise we have a primitive triangle with legs $|E\pm C|,C$
and hypotenuse $w^h$. If $C$ is even, part (ii) of the lemma
applies. If $C$ is odd, then $s=1$, $C=u^h$ and part (i) applies
to $w^{2h}-u^{2h}=(E\pm C)^2$. These contradictions prove the claim.
\end{proof}

The exception is necessary since $3^4-1=2^4\cdot5$. Dropping the
parity condition also fails, as $5^4-3^4=2^5\cdot17$ shows.

\begin{corollary}\label{cor:powers}
For every prime $P$, every $e\ge0$, every even $m\ge4$, and
$A>B>0$ coprime with $B$ an odd prime power or $B=2$, one has
$A^4-B^4\ne P^e Z^m$ for all positive integers $Z$.
If $A,B$ are both odd the same holds for arbitrary $B>1$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:powers}]
Take $2h\mid m$ as above. For odd $A,B$, an odd $P$ makes
$v_2(A^4-B^4)$ even. For $P=2$ no odd prime is exceptional,
already excluded in the first case of the preceding proof.
For opposite parities use the argument of~\eqref{eq:parity}--\eqref{eq:gap}
with $x=A$, $q=B$. At most one of the three factors contains $P$.
The only use of $q$ prime for odd $q$ was that the coprime odd
factors of the odd leg in the triangle force the smaller one to
equal one. A prime power has the same property. The gap estimate
for $h\ge5$ also works for $h=3$, since $w^2>\sqrt{2}w^{3/2}+1$
for every $w\ge3$. This proves the corollary and completes
Theorem~\ref{thm:main}(ii).
\end{proof}

\subsection{Infinitely many predicted solutions}
The construction uses two simultaneous prime values. One will
be the base $q$, the other the coefficient $p$. The integer $b$
is fixed before either polynomial is chosen, so the same construction
also controls the power of two dividing $y$.

For an integer \(m\ge3\) coprime to 6 and fixed \(b\ge1\), put \(C=2^{m-3}b^m\). We use the simultaneous-prime form of Schinzel's Hypothesis H~\cite{SS}. A finite family of nonconstant irreducible integral polynomials with positive leading coefficients, whose product has no fixed prime divisor, takes simultaneous prime values infinitely often at positive integers.

\begin{proposition}\label{prop:h}
The polynomials \(F(T)=T^m-C\) and \(G(T)=T^{2m}+C^2\) are irreducible over \(\mathbb Q\). Their product has no fixed prime divisor.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:h}]
All complex roots of either polynomial have absolute value \(C^{1/m}\). If a monic factor of degree \(d\) is defined over \(\mathbb Q\), it has integer coefficients by Gauss's lemma and constant term of absolute value \(C^{d/m}\). Consequently \(m\mid d\,v_2(C)\), where \(v_2(C)=m-3+m v_2(b)\) is prime to \(m\). Thus \(m\mid d\). For \(F\) this proves irreducibility. For \(G\) a proper factor would have odd degree \(m\), hence a real root, impossible. At a prime dividing \(C\) take \(T=1\), and at any other prime take \(T=0\). These choices give the asserted local property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iii)}]
For simultaneous prime values at sufficiently large \(a\), set
\[
             q=a^m-C,\quad p=a^{2m}+C^2,\quad x=a^m+C,\quad y=2ab.
\]
The identity \((A+C)^4-(A-C)^4=8AC(A^2+C^2)\) gives~\eqref{eq:luca} for \(n=2\). Since \(q>2C\), one has \(q\nmid x\). Also \(C\) is even and \(q\) odd, so \(a\) is odd. This proves Theorem~\ref{thm:main}(iii). The specialization \(b=1\) and \(m\) prime was already described in~\cite[p.~270]{BDLT}. The argument here includes \(m=25,35,49\) and all other composite exponents prime to 6. The irreducibility and local tests do not supply simultaneous prime values unconditionally.
\end{proof}

\subsection{Simultaneous exponents with a common powered base}
The same local analysis can be made for arbitrarily many exponents
at once. We determine the extra condition for the free parameter
itself to be prime. A common parameter for all exponents is essential
to this assertion.

\begin{theorem}\label{thm:simultaneous}
Let $\mathcal M$ be a nonempty finite set of integers $m\ge3$
prime to six. Fix $b\ge1$, and write $C_m=2^{m-3}b^m$.
Assume Schinzel's Hypothesis H. There are infinitely many positive
integers $a$ such that all the following numbers are distinct primes
as $m$ ranges over $\mathcal M$:
\[
 x_m=a^m+C_m,\qquad q_m=a^m-C_m,\qquad p_m=a^{2m}+C_m^2.
\]
Each solves $x_m^4-q_m^4=p_m y^m$ with the \emph{same} $y=2ab$.
One may require $a$ itself to be prime for infinitely many such
choices if and only if $15\mid b$. Necessity is unconditional.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:simultaneous}]
The argument of Proposition~\ref{prop:h} applies also to
$T^m+C_m$. All the binomials are distinct since the $m$ are
distinct odd integers and the paired constants have opposite signs.
Their product has no fixed prime divisor. At a prime dividing
$2b$ choose $T=1$, and elsewhere take $T=0$. Hypothesis H therefore
applies. Any two distinct polynomials can agree at only finitely many
integers, and we may take $a$ large enough to have all $q_m>2C_m$.
The identity above gives the equations and forces $a$ odd.

For the stronger requirement adjoin the polynomial $T$. For a
prime $\ell\nmid2b$ write $t=T/(2b)$ in $\mathbb F_\ell^\times$.
The product of the three polynomials belonging to $m$ equals
$T^{4m}-C_m^4$. Its vanishing is equivalent to
\[
                          2^{12}t^{4m}=1 .
\]
At $\ell=3,5$ this holds for every nonzero $t$, so if either prime
does not divide $b$ there is a fixed prime divisor. All polynomial
values eventually exceed that divisor, proving necessity.
Suppose now $15\mid b$. At primes dividing $2b$ take $T=1$ as
before. At a remaining prime choose $t=1$ unless it divides
$2^{12}-1=3^2\cdot5\cdot7\cdot13$. For $7,13$ choose a generator
of the multiplicative group. Its order is divisible by three,
whereas $4m$ is not. This single choice works for every $m$.
There is no fixed prime divisor, so Hypothesis H applies again.
\end{proof}

For instance, with $b=15$ and $\mathcal M=\{5,7,25,35\}$ this
predicts twelve distinct primes for a common $y=30a$ with $a$
prime. For $b=1$ the three polynomials per exponent remain
admissible, but an additional prime parameter is impossible for
large $a$. The finite-set quantifier does not give one $a$ for
infinitely many exponents.

\section{Height inputs and the two small dyadic orders}\label{sec:two}
We now turn to $n\ge3$. A sum or difference of two odd powers
can have order one or two at the prime two, even when every odd
prime occurs to high order. These two cases require a local estimate.
We formulate it for both rational and Eisenstein integers so that
it can also be used after factoring a sum of cubes.

\subsection{The comparison used here}
Let \(\zeta\) be a primitive cube root of unity, \(\rho=\zeta-\zeta^2\), and \(\mathcal E=\mathbb Z[\zeta]\), so \(\rho^2=-3\). A primitive sum is a relation \(A=B+C\) of pairwise coprime nonzero elements over \(\mathbb Z\) or \(\mathcal E\). In the latter ring \(k\)-fullness refers to prime ideal orders. Put
\[
 M=\max(|A|,|B|,|C|),\quad H=\log M,\qquad
         (\alpha,\beta,\gamma)=(|A|,|B|,|C|)/M .
\]
The absolute values at infinity are complex moduli. A zero sum
is treated by moving one term to the other side. We use
\(v_\rho\) for the integer order of the prime ideal \((\rho)\),
so \(v_\rho(3)=2\). Finite valuations at \(v\mid p\) satisfy \(v(p)=1\). For a Galois extension \(K/\mathbb Q\) containing the fibre
coordinates, put \(n_v=[K_v:\mathbb Q_p]/[K:\mathbb Q]\), so
\(\sum_{v\mid p}n_v=1\). All finite decimals below denote exact rationals.

\begin{hypothesis}[\(\mathcal H_B\)]\label{hyp:B}
We assume the following statements in the indicated scope. The
numbering refers to the preprints of 14 December 2026.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We take from~\cite[Theorem~1.1]{B} the exclusion of primitive
sums of three positive perfect powers with exponents at least three.
For~\eqref{eq:luca} we only need the case with two cubes, allowing
a term to be moved across the equality.
\item From~\cite[Theorem~1.2]{B} we use only \(M<2^{57}\) for
primitive rational integer sums of three \(3\)-full terms with
at least two \(4\)-full terms.
\item We assume the height and local gain comparisons below, including
positive dyadic orders one and two in the \emph{global} inequality.
The dihedral cover \(D\) is used for rational integers with
\(|A|\le\min(|B|,|C|)\). The second cover \(X\) is used over either
ring, in arbitrary order. We take the mean-height and admissibility
rules of~\cite[Lemmas~3.1--3.3]{B}, the spectral inequality
\cite[Theorem~3.3]{SP} in the single-mark form
\cite[(4.3)]{B}, the scalar bounds (4.4) and the averaged
comparison (4.6) there. For the local tests we use
\cite[Lemmas~4.1--4.2, 5.1--5.3, 6.2, 6.4 and 6.5]{B}.
The archimedean bounds are those of~\cite[Lemma~7.2 and proof of
Theorem~1.3]{B}. We derive the two small dyadic losses from the
first-order and zero-weight tests in Lemma~\ref{lem:dyad}.
\end{enumerate}
\end{hypothesis}

Part (i) is used in Section~\ref{sec:trace} only at \(s=0\), where
\(s\) counts powers of two. The bound in (ii) is used
in Section~\ref{sec:powers} at dyadic orders zero or at least three.
The sharper Eisenstein cutoff for the optional fourth-power
check is not assumed. The comparisons in (iii) supply all other
height cutoffs. In particular, the full assertion of Beal alone
would leave those cutoffs unproved.

For the comparison let \(d=2\) on \(D\), \(d=4\) on \(X\), and
let \(\mathcal R,f\) denote the archimedean and scalar terms
respectively. At a finite place \(v\), use a target \(\gamma_v\)
constant on the fibre, and write \(\lambda_v\) for its loss.
Then the assumed inequality is
\begin{equation}\label{eq:height}
 \sum_p\log p\sum_{v\mid p} n_v \gamma_v
 <\frac{H}{3d}+\mathcal R+\frac14\log 3+f
             +\sum_p\log p\sum_{v\mid p}n_v\lambda_v .
\end{equation}
The fibres have \(3d\) marks, given below in local coordinates.
The spectral profile has two layers on \([1,2)\) and one on
\([2,5)\) for \(D\), and two on \([1,4)\) for \(X\), with zero
layers elsewhere. The targets \(\gamma_v\) are nonnegative multiples of \(v(A)\) on \(X\), and linear combinations of \(v(B),v(C)\) on \(D\). The loss \(\lambda_v=\gamma_v-\overline{g_v+\delta_v}\) subtracts the arithmetic mean over the fibre of the local gain
\(g_v\) after flag charges and the finite height correction
\(\delta_v\). The admissible gains are the finitely supported
lower bounds in~\cite[(4.2)]{B}. We use the upper bounds \(f_X\le-.31891\), \(f_D\le-.256040\). For rational sums \(\mathcal R_X<.368\) and \(\mathcal R_D<.313\) in the indicated domains. For Eisenstein sums on \(X\) with \(|A|=M\), \(\mathcal R_X<.4008\).

We record the consequences at odd primes used in
\eqref{eq:height}. The lemma numbers in the next two items refer
to~\cite{B}.
\begin{itemize}
\item For \(X\) set \(G_3=.10009,\ G_4=.10729\). For \(p>3\), if the positive orders in \(A\) are at least \(k\in\{3,4\}\) and in \(B,C\) at least 4, then \(\gamma_v=G_k v(A)\) gives \(\lambda_v\le0\). This follows from Lemma 5.3 and the increment \(T_X=.1162675>G_4\). At 3 the loss is at most \(5/36\) for rational inputs with positive orders at least three, and \(7/18\) for Eisenstein inputs with positive orders at \(\rho\) at least four, by Lemma 6.5. Decreasing the target leaves an upper bound on the loss valid.
\item For \(D\), suppose the positive orders in \(A,B,C\) are at least \(3,5,4\), respectively. Write
\[
 b_0=.12199+(.146745-.12199)/5,\qquad b_1=.05112.
\]
The target \(b_0 v(B)+b_1 v(C)\) gives loss at most zero at \(p>3\) and \(7/78\) at 3. Indeed an order \(j\ge5\) in \(B\) has gain budget at least \(4(.12199)+(j-4)(.146745)\) before allowing the stated loss at 3, and \((j-4)/j\ge1/5\). For \(C\) the increment after order four is \(.0537725>b_1\). These are the bounds of Lemmas 5.3 and 6.4.
\end{itemize}

\subsection{Local coordinates at two}
In both rings the base field is unramified at 2. Write \(v=v_2\) on an algebraic closure with \(v(2)=1\). The fibre parameters from~\cite[(3.1)]{B} satisfy
\[
 w^d=-B/C=1-A/C,\qquad
 U^3=\eta\,\frac{1+w}{1-w},\qquad
      \eta=1\ \text{on }D,\quad \eta=i\ \text{on }X,\quad i^2=-1 .
\]
Each root pair \((w,U)\) gives the mark
\([1-U:\zeta-\zeta^2 U]\). For \(w\) a unit the correction in~\cite[Lemma 3.2]{B} is
\(\delta_v=\min(v(1-w),v(1+w))/3\).
If \(v(w)\ne0\) the correction is zero. We use the first-order coefficient \(\partial\) of~\cite[Lemma 4.1]{B}. For integral algebraic inputs satisfying a polynomial relation over \(\mathbb Z_2\), its formally differentiated expression is integral. Logarithmic coefficients respect products for compatible root choices and changes of those choices give integral errors. In particular unramified units have integral logarithmic coefficient, while for nonzero elements of the unramified base the bound is \(-1\).

The integral chart afforded by~\cite[(3.2)]{B} preserves nonpositive lower bounds for \(v(\partial U)\) when \(U\) is a unit. Its matrix has unramified entries and unit determinant, so one can divide by a unit coordinate. If \(v(\partial U)\ge-\ell\), \(\ell\ge0\), the zero-weight tests of~\cite[Lemma 5.2]{B} give
\begin{equation}\label{eq:zero}
 g_{D,2}\ge -5\ell/13+(5/13)\min(\ell,1/2),\qquad
 g_{X,2}\ge\min(0,1/3-\ell/2).
\end{equation}

\begin{lemma}\label{lem:dyad}
Assume the local tests of Hypothesis~\ref{hyp:B}(iii) and let
\(G\ge0\). Suppose \(s=v(A)\in\{1,2\}\). On \(D\) with target zero, \(\lambda_2\le1/39\). On \(X\) with target \(Gs\), one has
\[
                   \lambda_2\le\max(G+1/3,2G).
\]
If \(A\) is a unit and \(s=v(BC)\in\{1,2\}\), then on \(X\) with target zero the loss is at most \(13/24\).
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:dyad}]
First take \(s=v(A)\). The two valuations \(v(1\pm w)\) equal \(h=s/d\). For \(d=2\) their sum is \(s\). If unequal the smaller would be 1 by taking the sum of the two factors, forcing \(s>2\). For \(d=4\) apply the same reasoning first to \(w^2\), then to \(w\). Thus \(V=(1+w)/(1-w)\) is a unit and \(\delta_v=h/3\).

Since \(w^d\) is an unramified unit, \(v(\partial w)\ge-v(d)\). For \(s=2\), the element \(w^{d/2}\) is a square root of \(1-4u\) for an unramified unit \(u\). These two square roots lie in an unramified extension, since they are \(1+2z\) with \(z^2+z=-u\), a polynomial with separable reduction. Thus \(v(\partial w)\ge-v(d/2)\) in this case. The integral error in the relation \((1-w)V=1+w\) gives
\[
 (1-w)\partial V-(1+V)\partial w\in\mathcal O_{\mathbb C_2},\qquad
 v(\partial V)\ge\min\{-h,1-2h+v(\partial w)\}.
\]
Here \(1+V=2/(1-w)\). The relation \(i^2=-1\) gives \(v(\partial i)\ge-1\). As \(3U^2\) is a unit, one may take \(\ell=1\) on \(D\) and \(\ell=3/2,1\) on \(X\) for \(s=1,2\), respectively. On \(D\), \eqref{eq:zero} gives loss at most \(5/26-1/6=1/39\). On \(X\) the bounds are \(G+5/12-1/12\) and \(2G+1/6-1/6\).

Now take \(s=v(BC)\). Replace \(w\) by \(T=w\) or \(w^{-1}\) with \(v(T)=s/4\). Then \(T^4\) belongs to the unramified field, so
\[
                  v(\partial T)\ge s/4-2-1=s/4-3.
\]
Both \(1\pm T\) are units. In \(U^3=\pm i(1+T)/(1-T)\) the coefficient of \(\partial T\) has valuation 1. We get \(v(\partial U)\ge s/4-2\). Taking \(\ell=2-s/4\) in~\eqref{eq:zero}, with zero correction, bounds the loss by \(7/8-1/3=13/24\). All bounds hold on each branch of the fibre.
\end{proof}

\begin{lemma}[Eisenstein height with unrestricted order at two]\label{lem:height}
Under \(\mathcal H_B\), any primitive sum in \(\mathcal E\) whose positive prime ideal orders away from 2 are at least four satisfies
\[
                    H<48.39<70\log2 .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:height}]
Choose a largest term as \(A\), changing signs if needed. Use \(G_4 v(A)\) on \(X\). The left side of~\eqref{eq:height} is \(G_4H\) by the product formula. At 2, Lemma~\ref{lem:dyad} and~\cite[Lemma 6.2]{B} bound all losses by \(13/24\), including the all-unit case and order three. Consequently
\[
             (G_4-1/12)H
 <.4008+(1/4+7/18)\log3-.31891+(13/24)\log2 .
\]
The divisor \(G_4-1/12\) is positive. For this division and all
subsequent decimal cutoffs one can enclose \(\log x\) for \(x=2,3\)
using \(u=(x-1)/(x+1)\) and
\[
 0\le\log x-2\sum_{i=0}^{34}\frac{u^{2i+1}}{2i+1}
 \le\frac{2u^{71}}{71(1-u^2)} .
\]
Indeed, integrating the remainder of the geometric series for
\(2/(1-u^2)\) gives the right endpoint. Substitution of upper
endpoints for positive terms and lower endpoints for subtractions
gives the stated strict bound.
\end{proof}

\section{Odd prime multiplicities for exponents at least four}\label{sec:powers}
\begin{proof}[Proof of Theorem~\ref{thm:odd}\textup{(a)}]
Write \(A=a^r+b^t\) or \(A=|a^r-b^t|\) and put the two powers, with signs, in positions \(B,C\). Suppose \(\operatorname{odd}(A)\) is 3-full. The sum is primitive. Put \(s=v_2(A)\).

\par\smallskip\noindent\textit{Height cutoffs.}\quad
There are three size bounds to keep track of. The first applies
to either sign when the dyadic order already meets the multiplicity
condition or is zero. At orders one and two, a sum is always the
largest term. A difference can be much smaller, which is why its
height bound is weaker.

If \(s=0\) or \(s\ge3\), then all terms are 3-full and two are 4-full. The final assertion of~\cite[Theorem 1.2]{B} gives \(M<2^{57}\). The stronger exclusion in~\cite[Corollary~7.3]{B} would also
dispose of this branch. We use only the size bound and perform
the enumeration below.

Suppose \(s=1,2\), so \(a,b\) are odd. If \(\alpha=A/M\ge1/2\), measure \(A\) on \(X\) at rate \(G_3\). Lemma~\ref{lem:dyad} gives loss \(<.434\). The odd-prime bounds of Section~\ref{sec:two} give
\begin{equation}
 (G_3-1/12)H<.368+(1/4+5/36)\log3-.31891
                       +.434\log2-G_3\log\alpha.
\end{equation}
Thus \(H<50.52<74\log2\). For the sum, \(\alpha=1\) gives \(H<46.38<67\log2\).

If \(\alpha<1/2\), the sign is negative and \(A\) is smallest. At least one of \(r,t\) is odd, since odd squares are \(1\bmod8\). Put the power with odd exponent, necessarily at least five, in position \(B\). The other exponent is at least four. The target on \(D\) from Section~\ref{sec:two} sums to \(b_0\log|B|+b_1\log|C|\). One of the logarithms is \(H\), and the other exceeds \(H-\log2\). Since \(b_0>b_1\), \eqref{eq:height} gives
\[
 (b_0+b_1-1/6)H
 <.313+(1/4+7/78)\log3-.256040+(1/39+b_0)\log2 .
\]
It follows that \(H<47.04<74\log2\). This establishes the cutoffs for both signs.

\par\smallskip\noindent\textit{Enumeration of the odd parts.}\quad
The following step is a computer-assisted exhaustion of the three
ranges. We describe the sets of integers used in it, including the
treatment of repeated representations and the value one.

For \(M<2^j\) we construct an exact lookup table of odd values \(u^3v^4w^5\) below \(2^j\) if \(j=57\), and below \(2^{j-1}\) otherwise. This includes 1. Each prime exponent \(d\ge3\) equals a sum of 3's, 4's and 5's, as follows by choosing \(3,4\) or 5 with the same residue as \(d\) modulo 3. Thus the table contains precisely the odd 3-full integers in range, with possible repetitions.

For equal exponents we try \(4\le r=t<j\) and \(a>b\ge1\) with \(a^r<2^j\). For general exponents we replace each by its least divisor at least four, raising its base to the corresponding quotient. Represent 1 by \(1^4\). This preserves each value and coprimality. Equal reduced exponents are already covered. Otherwise order the reduced exponents as \(4\le r<t<j\), since the base at \(t\) exceeds one. For each allowed exponent list we examine all pairs of powers below \(2^j\), dropping \(A=0\) and \(A\ge2^j\). We filter by the specified \(s\). At \(j=67,74\) both bases must be odd and at \(j=74\) the two exponents cannot both be even. The test is exact membership of \(\operatorname{odd}(A)\), followed by coprimality of the bases.

For clarity, an exponent remains after reduction precisely when
none of its proper divisors is at least four. Such exponents are
$4,6,9$ and the primes at least five. Indeed, for a composite
exponent $h$, dividing by its smallest prime factor must leave
either two or three. For a chosen exponent $h$ the largest possible
base is $\lfloor(2^j-1)^{1/h}\rfloor$. If the base is one, we
keep it only at $h=4$ in the mixed search. The equal-exponent
search uses every exponent in its stated range, which may repeat a
value. In the last two rows we test odd bases only. Two even
exponents in the last row would give a difference divisible by
eight. Finally, for $s\ge1$ the odd part is less than $2^{j-1}$,
justifying the smaller membership table.

\begin{center}\small
\begin{tabular}{@{}rccrrr@{}}
\toprule
\(j\)&Sign&\(s\)&Equal tests&Mixed tests&Coprime hits\\
\midrule
57 & \(+\) & \(0,\ \ge3\) & 135\,007\,100 & 59\,697\,181 & 0\\
57 & \(-\) & \(0,\ \ge3\) & 193\,057\,248 & 66\,712\,228 & 0\\
67 & \(+\) & \(1,2\) & 1\,418\,796\,475 & 298\,207\,111 & 0\\
74 & \(-\) & \(1,2\) & 76\,514\,422 & 2\,164\,422\,211 & 0\\
\bottomrule
\end{tabular}
\end{center}
The $4\,412\,413\,976$ comparisons precede the coprimality test. A value can occur with several representations. The zero final column rules out a 3-full odd part, proving part (a).
\end{proof}

\section{Two cubes and a dyadic multiple of a power}\label{sec:trace}
Consider the equation
\begin{equation}\label{eq:cube}
               x^3+y^3=2^s Z^m,\quad s\ge0,\quad Z\ge1,\quad m\ge3
\end{equation}
with coprime signed nonzero bases \(x,y\) of distinct absolute values. Absorb the power of two in \(Z^m\) into \(2^s\), so \(Z\) is odd.
\begin{lemma}[Reduction to the trace condition]\label{r6:trace}
Under $\mathcal H_B$, a solution of~\eqref{eq:cube} has $s>0$ and
$3\nmid m$. For $k=4$ if $4\mid m$, and otherwise for a prime $k\ge5$
dividing $m$, it yields $k<50$, $j\in\{0,1\}$ and coprime
positive $\xi,\psi$ of opposite parity with $3\nmid\xi$ and
$N=\xi^2+3\psi^2\ge7$ satisfying~\eqref{eq:box} and~\eqref{eq:test}.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r6:trace}]
 If \(s=0\), move any negative cube to the other side and use
\cite[Theorem~1.1]{B}. All three bases are nonzero and can be made
positive this way. A prime dividing \(Z\) and either base would
divide both \(x\) and \(y\), so the resulting sum is primitive. Hence \(s\ge1\) and both bases are odd.

\par\smallskip\noindent\textit{The linear factors.}\quad
The factor $x+y$ contains the entire power of two. The other two
linear factors are conjugate, and the ramified prime above three
is their only possible common divisor. Removing it will turn their
prime ideal multiplicities into multiples of the chosen exponent.

Put
\[
 S=x+y,\quad Q=x^2-xy+y^2,\quad
 L=\zeta x+\zeta^2y=\zeta S-\rho y,\qquad j=\mathbf 1_{3\mid S}.
\]
Then \(S>0\), \(L\bar L=Q\) and \(SQ=2^s Z^m\). Also \(S+L+\bar L=0\). The prime above 3 has generator \(\rho\). A prime ideal dividing two of \(S,L,\bar L\) divides all three, hence \(\rho y\). Since \(\gcd(S,y)=1\), it must lie over 3. If \(3\mid S\), then \(3\nmid y\) and the orders at \(\rho\) of \(\zeta S,\rho y\) are at least two and exactly one, respectively. Otherwise \(L\) is a unit there. Thus \(v_\rho(L)=v_\rho(\bar L)=j\), \(v_3(Q)=j\), and
\begin{equation}\label{eq:eis}
                   S/\rho^j,\qquad L/\rho^j,\qquad \bar L/\rho^j
\end{equation}
form a primitive zero sum. The quotient \(\bar L/\rho^j\) differs from the conjugate of \(L/\rho^j\) by the sign \((-1)^j\). Since \(Q\) is odd, the prime over 2 occurs only in \(S\).

For each divisor \(k\ge3\) of \(m\), write \(Z_0=Z^{m/k}\). All prime ideal orders of \(L/\rho^j\) are multiples of \(k\). Indeed only one linear factor contributes outside 3, and outside the primes above 2 and 3 the factorization of \(SQ\) has orders divisible by \(k\). The Euclidean norm on \(\mathcal E\) is \(\mathcal N(u+v\zeta)=u^2-uv+v^2\). Rounding the two coordinates of a quotient leaves squared modulus at most \(3/4\), giving the Euclidean algorithm. Hence
\begin{equation}\label{eq:root}
                L=\rho^j\epsilon\theta^k,\qquad
                \epsilon\in\{\pm1,\pm\zeta,\pm\zeta^2\},\quad \theta\in\mathcal E .
\end{equation}
Writing \(N=\mathcal N(\theta)\) gives
\begin{equation}\label{eq:norm}
         Q=3^jN^k,\qquad 3^j S=2^s(Z_0/N)^k,\qquad \gcd(N,6)=1 .
\end{equation}
Here \(N\mid Z_0\), since \(N\) is odd and \(N^k\mid 2^s Z_0^k\). These factorizations follow the descent of~\cite[\S2.2]{B}, retaining the prime over 2 in \(S\).

\par\smallskip\noindent\textit{Cubes on the right.}\quad\label{sec:dyadic-cube}
When the exponent is divisible by three the power of two need
only be tracked modulo three. Two residue classes lead to classical
equations. The third permits a descent in the same quadratic ring.

If \(3\mid m\), write~\eqref{eq:cube} as \(x^3+y^3=2^r z^3\), with \(r\in\{0,1,2\}\) and \(z>0\). Fermat's theorem for cubes excludes \(r=0\), and~\cite[Main Theorem, part 1]{DM} excludes \(r=1\). We give the descent for \(r=2\).

Choose a primitive solution \(x^3+y^3=4z^3\) with \(z\) least. Modulo 9, the cube residues \(0,\pm1\) force \(3\mid z\). Hence \(j=1\) and \(v_3(S)=3v_3(z)-1\ge2\). We have \(L/\rho=\zeta S/\rho-y\equiv\pm1\bmod 3\mathcal E\). Every cube in \(\mathcal E\) reduces modulo \(3\mathcal E\) to \(0,\pm1\), as is seen by expanding in \(1,\zeta\). Only the units \(\pm1\) are congruent to such a nonzero residue. Thus the sign in~\eqref{eq:root} can be absorbed for \(k=3\), giving \(L=\rho(u+v\zeta)^3\). The coefficient of \(\zeta\) in \((u+v\zeta)^3\) is \(3uv(u-v)\), so
\[
             S=9uv(u-v),\qquad 4z^3=(3N)^3uv(u-v).
\]
A common prime of \(u,v\) would divide both coordinates of \(L=-y+(x-y)\zeta\), impossible. So \(u,v,u-v\) are pairwise coprime, and \(3N\mid z\) since \(3N\) is odd. Exactly one of the three factors is 4 times a signed cube, the others signed cubes. Putting \(w=u-v\) and rearranging \(u-v-w=0\) with the exceptional factor on the right and adjusting signs yields a new solution \(x'^3+y'^3=4z'^3\) with \(0<z'\le z/(3N)<z\). This contradicts minimality.

\par\smallskip\noindent\textit{The root box for the other exponents.}\quad
Assume now \(3\nmid m\). Choose \(k=4\) if \(4\mid m\), and otherwise a prime \(k\ge5\) dividing \(m\). In~\eqref{eq:eis}, all positive orders outside 2 are at least four. In fact, at \(\rho\) the only possible positive order is \(2kv_3(Z_0)-3\ge5\) in \(S/\rho\). Let \(M\) be the largest modulus of the three terms in~\eqref{eq:eis}. By Lemma~\ref{lem:height},
\begin{equation}\label{eq:box}
           N^k\le M^2<2^{140},\qquad 3^jS\le3^{3/2}M<2^{73}.
\end{equation}
Since \(x,y\) are odd, of unequal absolute values, \(Q\ge7\). For like signs this follows from \(Q=(x-y)^2+xy\). For opposite signs \(Q=x^2+|xy|+y^2\). Hence \(N>1\). Each prime \(\ell\mid N\) is prime to \(6S\) and \(y\), using \(Q=S^2-3xy\). Thus \(-x/y\) has order three modulo \(\ell\), so \(\ell\ge7\). Now \(7^{50}>2^{140}\) gives \(k<50\).

Since \(\gcd(k,6)=1\) for \(k\ge5\), every unit in~\eqref{eq:root} can be absorbed. For \(k=4\), every unit is a fourth power up to sign. In either case arrange \(L=\pm\rho^j\theta^k\). Modulo \(2\mathcal E\) the residue field is \(\mathbb F_4\), and \(L\equiv\rho\equiv1\). Since \(3\nmid k\), this implies \(\theta\equiv1\bmod 2\mathcal E\). Write \(\theta=\xi+\psi\rho\) with integral \(\xi,\psi\) of opposite parity, because \(\rho=1+2\zeta\). A common prime divisor of \(\xi,\psi\) would divide both coordinates of \(L\), and \(3\nmid \xi\) since \(3\nmid N\). Thus \(\xi\ne0\), and if \(\psi=0\), coprimality would
force \(|\xi|=1\) and hence \(N=1\). The absolute trace and norm are invariant under negation and conjugation of \(\theta\) with \(j\) fixed, so the necessary tests can be made with \(\xi,\psi>0\).

\par\smallskip\noindent\textit{The trace test.}\quad
The norm bounds the search region, but the trace remembers the
factor $S$. This supplies a second necessary condition that uses
only two integers, even when the original exponent $m$ is large.

Write \(X_k+Y_k\rho=(\xi+\psi\rho)^k\). Since \(\rho^2=-3\), these
two integers are determined by
\[
 (X_0,Y_0)=(1,0),\qquad
 (X_{i+1},Y_{i+1})=(\xi X_i-3\psi Y_i, \psi X_i+\xi Y_i).
\]
Taking the trace in~\eqref{eq:root} gives the necessary condition
\begin{equation}\label{eq:test}
 T=3^jS=
 \begin{cases}
       2|X_k|&j=0,\\
       18|Y_k|&j=1,
 \end{cases}
 \qquad T>0,\qquad \operatorname{odd}(T)\ \text{is a \(k\)-th power}.
\end{equation}
Indeed \(\operatorname{Tr}(\rho(X_k+\rho Y_k))=-6Y_k\). For \(k=4,j=1\), \(Y_4=4\xi\psi(\xi^2-3\psi^2)\) is divisible by 8. Then \(v_2(S)\ge4\), and all three terms of~\eqref{eq:eis} are 4-full. For the optional check only, adding the bound of~\cite[Theorem~1.3]{B} gives \(M<2^{55}\), so \(N^4<2^{110}\) and \(N<2^{28}\).
\end{proof}

\subsection{Removing both quartic searches}\label{sec:byhand}
\begin{proposition}\label{prop:quartic-hand}
Let $\xi,\psi>0$ be coprime, of opposite parity, with $3\nmid\xi$.
For $k=4$ condition~\eqref{eq:test} fails for $j=0$ without a
size restriction. For $j=1$ it implies
$\psi\ge9\cdot41^4$, hence $N>2^{35}$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:quartic-hand}]
We need the fact that $Y^2=X^3-9X$ has no rational point with
$Y\ne0$. For clarity use the same two-isogeny calculation as in
Lemma~\ref{lem:triangle}. Its squareclass image consists of
$1,-1,3,-3$, all represented by rational two-torsion including
infinity. On the partner $Y^2=X^3+36X$ the only possible classes
are $1,2,3,6$ by positivity. The class $b$ would require
\[
 c^2=b u^4+(36/b)v^4,\qquad \gcd(u,v)=1.
\]
For $b=3$ or $6$, divide by three after observing $3\mid c$.
Reduction modulo three then forces $3\mid u,v$. For $b=2$ one
first obtains $3\mid c,u$. Dividing by nine gives
$(c/3)^2=18(u/3)^4+2v^4$, forcing $3\mid v$. Thus the rank is zero.
The orders at $5,7$ are $4,8$, respectively, by substitution.
The rational torsion is therefore precisely the four points already
exhibited.

In particular there are no three increasing rational squares
$a^2,b^2,c^2$ with $a,b,c>0$ and common difference $3d^2$, $d>0$
rational. Otherwise the legs $A=(c-a)/d$, $B=(c+a)/d$ and
hypotenuse $C=2b/d$ form a rational triangle of area three.
Then $X=3(A+C)/B$, $Y=6X/B$ gives the excluded point, by
$A^2+B^2=C^2$ and $AB=6$.

For $j=0$, $X_4=\xi^4-18\xi^2\psi^2+9\psi^4\equiv1\pmod8$.
Indeed one variable is even and the other odd. Condition~\eqref{eq:test}
would give $X_4=w^4>0$ because negative odd fourth powers have
residue seven. But
\[
 w^4,\qquad(\xi^2-3\psi^2)^2,\qquad(\xi^2+3\psi^2)^2
\]
are squares with common difference $3(2\xi\psi)^2$.

For $j=1$, the odd part of
$72\xi\psi|\xi^2-3\psi^2|$ must be a fourth power. The three
variable factors are coprime in pairs since $3\nmid\xi$.
Thus the odd parts of $\xi,\psi$ have the forms $t^4,9u^4$,
respectively. Indeed the factor at three contributes two to the
order from $72$, and $3\nmid\xi^2-3\psi^2$.
Also $\xi^2-3\psi^2=\pm w^4$ with $w$ odd.
The residues for this difference modulo eight are $1$ and $5$,
so only the plus sign is possible. If $\xi$ is odd, then
$t^8-w^4=3\psi^2$. Put $T=t^2/w$ and $V=3\psi/w^2$.
Now $V^2=3(T^4-1)$ and $(3T^2,3TV)$ is again an excluded point.
If $\xi$ is even then $\psi$ is odd. The residue one forces
$v_2(\xi)=1$, so the equation reduces to
\[
                   w^4=4t^8-243u^8.
\]
If $41\nmid u$, division by $u^8$ modulo $41$ gives a contradiction.
The eighth powers including zero are $0,1,10,16,18,37$,
obtained from zero and the powers of $10$ of order five.
The fourth powers consist of these residues and their negatives.
Multiplying the six residues by four and subtracting $243$ gives
$3,7,2,26,34,28$, disjoint from the fourth powers.
Thus $41\mid u$ and $N\ge3\psi^2\ge3(9\cdot41^4)^2>2^{35}$.
\end{proof}

In particular the $k=4$ branch is excluded by~\eqref{eq:box}
without a trace search. In the $j=1$ case even the separate
$4$-full bound $2^{55}$ is unnecessary for this deduction.

\subsection{An order obstruction for all primes at least eleven}
\begin{proposition}\label{prop:hand-large}
For prime $k\ge11$ neither branch of~\eqref{eq:test} can hold
under~\eqref{eq:box}. This uses no list of defective Lucas pairs.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:hand-large}]
For $j=1$ the quotient $Y_k/\psi$ reduces modulo three to
$k\xi^{k-1}$ and is a unit there. Thus $2+v_3(\psi)$ is a
multiple of $k$, so $N^k\ge3^{(2k-3)k}>2^{140}$.

Suppose $j=0$ and put $R=X_k/\xi$. Its binomial expansion is
\[
 R=\sum_{i=0}^{(k-1)/2}\binom{k}{2i}\xi^{k-1-2i}(-3\psi^2)^i.
\]
It is odd and congruent to $1$ modulo three. For $q\mid\xi$
the reduction of $R$ is $k(-3\psi^2)^{(k-1)/2}$, so only $k$
can divide both $R$ and $\xi$. If $k\mid\xi$ the last term has
order one at $k$ and every other term has order at least two.
Then~\eqref{eq:test} forces $k^{k-1}\mid\xi$, contrary to
$\xi<2^{70/k}$. Thus $|R|=B^k$ and the odd part of $\xi$ is a
$k$th power. In particular $\xi$ is a power of two since
$3^k>2^{70/k}$.

We show $R\ne1$. For $\xi=1$ and $\psi$ even put
$t=v_2(k-1)$. The first term of $R-1$ has order
$t-1+2v_2(\psi)$. All later terms have strictly larger order,
since $v_2\binom{k}{2i}\ge t-v_2(2i)$ and
$2i-v_2(2i)>1$ for $i\ge2$. If $\xi$ is even, read the expansion
backwards. For each $j\ge1$ the coefficient of $\xi^{2j}$
contains $\binom{k}{2j+1}$ of order at least $t-v_2(2j)$.
Both binomial bounds follow by extracting $k(k-1)$ and dividing
by the product of the lower index and its predecessor.
Hence modulo $2^{t+1}$ only $k(-3\psi^2)^{(k-1)/2}$ survives.
This is $k$ since $-3\psi^2\equiv1\pmod4$ and repeated squaring
adds at least one to the order of the difference from one.
But $k\not\equiv1\pmod{2^{t+1}}$. As $R\equiv1\pmod3$,
also $R\ne-1$.

Take a prime $q\mid B$. Then $q\nmid6\xi\psi N$. Indeed $q\mid\psi$
would give $R\equiv\xi^{k-1}\not\equiv0$, and if $q\mid N$
exactly one of $\theta,\bar\theta$ vanishes in a residue field
above $q$ since their sum is $2\xi$. This would contradict
$\theta^k+\bar\theta^k=2\xi R$. In that field $\theta/\bar\theta$
has order $2k$, since its $k$th power is $-1$ and it cannot be
$-1$. A split $q$ is $1$ modulo three and $2k\mid q-1$.
An inert $q$ is $-1$ modulo three, and Frobenius exchanges the
two roots, so $2k\mid q+1$. Thus $q\equiv\pm1\pmod{6k}$.
But $B^k\le |X_k|\le N^{k/2}<2^{70}$, so $6k-1\le B<2^{70/k}$.
This is impossible for $k\ge13$.

At $k=11$, $B<83$ and the only possible prime is $67$,
since $65=5\cdot13$. Thus $B=67$ and $R=67^{11}$ by reduction
modulo three. If $\xi=1$ then $R\equiv1\pmod4$, impossible.
If $4\mid\xi$ then $R\equiv11(-3)^5\equiv7\pmod8$,
whereas $67^{11}\equiv3\pmod8$. This leaves $\xi=2$.
Substituting $\psi^2=0,1,4$ modulo five in the displayed expansion
gives only $1,2,4$ in some order, whereas $67^{11}\equiv3\pmod5$.
\end{proof}

\subsection{Remaining tests and independent checks}
\begin{proof}[Proof of Theorem~\ref{thm:odd}\textup{(b)}]
By Lemma~\ref{r6:trace} it suffices to eliminate the remaining trace parameters.
Only the rows for $5$ and $7$ remain necessary for the trace
search. We describe the optional quartic checks as well to retain
a reproducible comparison.

For \(k=4,j=0\), the large box is reduced by a sieve. We have
\[
               X_4=\xi^4-18\xi^2\psi^2+9\psi^4\equiv1\bmod8 .
\]
If $\xi$ is odd, the mixed term and the last term vanish modulo
eight. If $\psi$ is odd, the first two terms vanish and $9\psi^4\equiv1$.
This proves the congruence in both parity classes. Thus~\eqref{eq:test} forces \(X_4\) itself to be a positive fourth power, since a negative odd fourth power is \(7\bmod8\). For each \(\ell=5,13,17,29,37\), retain only pairs whose two residues are not both zero and for which \(X_4\bmod\ell\) belongs to the full set of fourth-power residues including zero. For fixed \(\xi\) the first three tests are periodic in \(\psi\) modulo \(1105=5\cdot13\cdot17\). Starting with the first positive \(\psi\) of the required parity in each retained class, step by 2210. The other two tests precede~\eqref{eq:test}. No primitive
pair can be lost when both residues vanish, since that would
give a common divisor of $\xi,\psi$. For each norm cutoff $N<B$ the
precise ranges are $1\le \xi\le\lfloor\sqrt{B-4}\rfloor$ and
$1\le \psi\le\lfloor\sqrt{(B-1-\xi^2)/3}\rfloor$. For a positive odd part $w$, it is enough to test membership
in the increasing list of odd $k$th powers below $2^{75}$.
Indeed, \eqref{eq:box} forces $w\le T<2^{73}$ for every possible
solution. Rounding the norm ceiling up to a power of two can
generate extraneous values of $T$ outside this range. Values
with $w\ge2^{75}$ may be discarded before the membership test. The fourth-power
condition can also be checked in the reverse order by using
\(
 X_4=(\xi^2-9\psi^2)^2-72\psi^4
\)
and comparing with the fourth power of the integer fourth root.
Both orders give \(1\,131\,866\) pairs before the coprimality test
at \(k=4,j=0\).

\begin{center}\small
\begin{tabular}{@{}rccrr@{}}
\toprule
\(k\)&\(j\)&Upper bound on \(N\)&Pairs tested&Hits\\
\midrule
4&0&\(2^{35}\)&1\,131\,866&0\\
4&1&\(2^{28}\)&40\,571\,292&0\\
5&0 and 1&\(2^{28}\)&81\,142\,584&0\\
7&0 and 1&\(2^{20}\)&316\,646&0\\
Primes \(11\) to \(47\)&0 and 1&\(2^{\lceil140/k\rceil}\)&3\,332&0\\
\bottomrule
\end{tabular}
\end{center}

All bounds are strict. The counts include every \(\xi,\psi>0\) with \(3\nmid \xi\), opposite parity and \(7\le \xi^2+3\psi^2\) below the displayed limit, after the sieve where required. Coprimality is tested after~\eqref{eq:test}. There are no hits. Thus~\eqref{eq:cube} is excluded. If \(3\mid r,t\), use \(a^{r/3}\) and \(b^{t/3}\) with suitable signs in that equation, proving Theorem~\ref{thm:odd}(b).
\end{proof}

\subsection{Completion of the product argument}
\begin{proof}[Proof of~\eqref{eq:mixed}, Corollary~\ref{cor:twoprimes} and Theorem~\ref{thm:main}\textup{(i)}, conditional part]
The sum and absolute difference of coprime positive integers share no odd prime factor. In either part of Theorem~\ref{thm:odd}, each factor has an odd prime with multiplicity not divisible by \(m\). These primes are distinct and their multiplicities are unchanged in the product. Only \(P\) could have this property in \(2^sP^e Z^m\). This proves~\eqref{eq:mixed} and Corollary~\ref{cor:twoprimes}. Taking \(a=|x|,\ b=q,\ r=t=n\) proves Theorem~\ref{thm:main}(i).
\end{proof}

\subsection{Iteration along the powers of two}
For a nonzero integer $T$ write
$\nu_m(T)=\#\{p>2:p\text{ prime},\ p\mid T,\ m\nmid v_p(T)\}$.
\begin{corollary}\label{stmt:r6:5}
Assume $\mathcal H_B$. For coprime positive $a,b$ with
$a^r\ne b^t$, suppose that either $r,t\ge4$ or $3\mid r,t$,
where $r,t$ are positive integers.
For $h\ge1$ and $m\ge3$,
\[
             \nu_m(a^{2^h r}-b^{2^h t})\ge h+1 .
\]
When $r,t\ge4$, the same $h+1$ primes can be chosen for all $m$,
with each occurring once or twice. Consequently in any representation
$|a^{2^h r}-b^{2^h t}|=2^s C Z^m$ with positive integers $C,Z$
and $s\ge0$, the coefficient $C$ has at least $h+1$ distinct
odd prime divisors.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:5}]
Set $U=a^r$ and $V=b^t$. The factors are $U-V$ and
$U^{2^i}+V^{2^i}$ for $0\le i<h$. At an odd prime dividing any
factor both bases are units. If the prime divides $U-V$, the ratio
$U/V$ has order one. If it divides the factor with index $i$,
the order divides $2^{i+1}$ but does not divide $2^i$, hence
equals $2^{i+1}$. The odd supports are pairwise disjoint.
Apply Theorem~\ref{thm:odd} to the initial difference and to each
sum separately. Every chosen valuation survives in the product,
and each is nonzero modulo $m$. Such primes must divide $C$.
\end{proof}

\subsection{Unconditional obstructions in a tower}\label{sec:tower}

A separate argument gives an odd-order prime in each factor
subject to one exception. The local restrictions in the proof
also give exact degrees over cyclotomic fields.

\begin{lemma}\label{lem:six}
For coprime $a>b>0$, the integer $a^6-b^6$ has a prime other
than two and three to odd order.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:six}]
Put $Q=a^4+a^2b^2+b^4$. It is odd. Its gcd with $a^2-b^2$ divides
three since reduction modulo $a^2-b^2$ gives $3b^4$. If three
divides $Q$, neither base is divisible by three, and
$Q=(a^2-b^2)^2+3a^2b^2$ has order exactly one there. A failure
of the lemma therefore gives $Q=cw^2$ with $c=1$ or $3$.
This would give
\[
 X=c(a/b)^2>c,\qquad Y=c^2aw/b^3,\qquad
 E_c:\quad Y^2=X(X^2+cX+c^2).
\]
We record the descent to handle both twists. As in
Lemma~\ref{lem:triangle}, the product of the two squareclass image
sizes on $E_c$ and its partner
\[
 E'_c:\quad Y^2=X(X^2-2cX-3c^2)
\]
equals $4\cdot 2^{\mathrm{rank}}$. The first image is positive
and supported on primes dividing $c$. The second is supported
on $-1,3$. For $c=1$ this bounds the product by four. For $c=3$
the first size is at most two, and on the partner the class $-3$
occurs at the point of order two with $X=0$. If the class $-1$
occurred there, writing $X=-u^2/v^2$ in lowest terms would give
\[
                   z^2=-u^4-6u^2v^2+27v^4 .
\]
Modulo three this forces $3\mid u$. Writing $u=3u_1$ gives
$z^2=27(v^4-2u_1^2v^2-3u_1^4)$. The parenthesis is congruent
to $1$ or $-1$ modulo three, making the order of the right side
three. Thus the second image has size two. Both ranks vanish.

The group orders at five and seven, obtained by summing the
quadratic characters of the displayed cubic and adding $p+1$,
are $8,8$ for $c=1$ and $4,8$ for $c=3$. Both primes are good
and reduction injects prime-to-residue-characteristic torsion.
Thus the respective rational torsion orders divide eight and four.
The only rational point of order two is $(0,0)$. For $c=1$
a point doubling to it would have $X^2=1$ by the duplication
formula $(X^2-c^2)^2/(4Y^2)$, and neither $X=1$ nor $X=-1$
is possible. Hence there is no point of order four or eight.
For $c=3$ the points $(3,\pm9)$, $(0,0)$ and infinity exhaust
the group. Neither curve has a rational point with $X>c$.
\end{proof}

\begin{theorem}[Independent odd supports]\label{thm:independent}
Let $a>b>0$ be coprime, $n\ge3$ and $h\ge1$. Define
\[
 D_{-1}=a^n-b^n,\qquad
 D_i=a^{2^i n}+b^{2^i n}\quad(0\le i<h).
\]
Their product is $a^{2^h n}-b^{2^h n}$. Their odd supports are
pairwise disjoint. The following assertions hold unconditionally.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $n\ge4$, every $D_i$ has an odd prime of odd multiplicity,
except for $D_{-1}=242$ at $(n,a,b)=(5,3,1)$. In that exception
$11$ has multiplicity two. For any fixed $q\in\{3,5\}$, one may
avoid $q$ in all the sums, and also in the difference if the odd
part of $n$ is at least five.
\item For every odd prime $p\mid n$, each $D_i$ has an odd prime
of multiplicity prime to $p$.
\end{enumerate}
In particular
\[
 \nu_m(a^{2^h n}-b^{2^h n})\ge h+1
\]
if $m\ge4$ is even and $n\ge4$, or if $m$ and $n$ share an odd
prime factor. This includes the two-prime exclusion for Luca's
equation in these ranges.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:independent}]
The disjointness follows from the order of $a^n/b^n$ as in the
previous proof. If an integer has no odd-order prime outside
$\{2,q\}$, it equals $Cz^2$ with $C\in\{1,2,q,2q\}$.
For a sum $D_i$ the two bases have unequal absolute values and
the exponent is at least four in part (i). Apply Bennett and
Skinner~\cite[Theorem~1.1]{BS} with these four coefficients.
The bases and $z$ are pairwise coprime since every prime dividing
a base is absent from the sum. None of their exceptions occurs
for two positive unequal bases with these coefficients.

For the difference write $n=2^j d$ with $d$ odd. When $d\ge5$
use the same theorem with $a^{2^j}$ and $-b^{2^j}$. Its only
possible exception here is $3^5+(-1)^5=2\cdot11^2$, requiring
$j=0$. When $4\mid n$, set $A=a^{n/4}, B=b^{n/4}$. If the odd
part of $A^4-B^4$ were a square, then either the entire difference
would be a square, contradicting fourth-power descent, or its
dyadic order would be odd. In the latter case both bases are odd.
Write $A^4-B^4=8UVW$ as in Theorem~\ref{thm:quartic}. Now
$v_2(U)$ is even, so disjointness makes $U,V,W$ all squares.
This contradicts the impossibility of two positive fourth powers
summing to a square. The only remaining case is $n=6$, treated
in Lemma~\ref{lem:six}.

For (ii), failure gives $u^p+v^p=2^s z^p$ with $u,v$ coprime,
nonzero and of distinct absolute values, by incorporating a
minus sign into $v$ if required. Reduce $s$ modulo $p$.
Exponent zero is excluded by Fermat's last theorem, exponent
one by Darmon--Merel. For $2\le s<p$ and $p\ge5$ use Ribet's
signed equation~\cite[Theorem~3]{R} exactly as in
Lemma~\ref{lem:ribet}. For $p=3$, $s=2$ use the descent of
Section~\ref{sec:dyadic-cube}. That descent uses only the
factorization and the assumption that both bases are odd, which
is automatic at $s=2$. Finally the primes selected in different
factors are distinct, and their valuations survive unchanged.
Even the exceptional multiplicity two in (i) obstructs every
even $m\ge4$.
\end{proof}

At $n=5,h=1,a=3,b=1$ there are exactly two odd prime factors,
$11$ and $61$, and the qualification at $m=2$ cannot be omitted.

\subsection{Exact Kummer degrees and simultaneous power residues}
For general formulas for degrees associated with finitely generated
subgroups of the rationals see Perucca, Sgobba and
Tronto~\cite{PST}. Here every new factor supplies a separate
obstruction. Write $d\ge2$ for the order of the radicals and
$\mu_d$ for the group of $d$th roots of unity.

\begin{theorem}\label{thm:kummer}
Under the basic assumptions of Theorem~\ref{thm:independent},
let $F$ be a finite abelian extension of $\mathbb Q$ containing
$\mu_d$. In either of the following cases
\[
    [F(D_{-1}^{1/d},D_0^{1/d},\dots,D_{h-1}^{1/d}):F]=d^{h+1}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item $d$ is odd and every prime of $d$ divides $n$.
\item $d$ is even, every odd prime of $d$ divides $n$,
$n\ge4$ and $(n,a,b)\ne(5,3,1)$. The field $F$ is unramified
at odd primes. Alternatively, if the odd part of $n$ is at least
five, it can be unramified outside $\{2,q\}$ for either fixed
$q=3$ or $5$.
\end{enumerate}
In particular the dyadic tower has maximal degree at all
$2$-power levels over the corresponding $2$-power cyclotomic
fields, subject only to the stated restrictions on $n,a,b$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:kummer}]
For each prime $p\mid d$ consider a product $u=\prod_iD_i^{e_i}$
where some $e_j$ is not divisible by $p$. For $p=2$ the private
odd-order prime of $D_j$ supplied by part (i) of the preceding
theorem is unramified in $F$. Its valuation on the product is
odd at each prime of $F$ above it, so $u$ is not a square there.
For odd $p$ part (ii) gives a rational valuation of $u$ prime
to $p$. Thus a positive real $p$th root has degree at least $p$
over $\mathbb Q$, since that prime has ramification index
divisible by $p$ in the field of the root. Its degree is exactly
$p$, and this real field has nonreal conjugates. If $u$ had a
$p$th root in $F$, it would contain the positive root since
$\mu_p\subset F$. This is impossible as every subfield of an
abelian extension is Galois.

Consequently the classes are independent modulo $p$th powers
over $F$ for each $p\mid d$. If $\prod_i D_i^{e_i}=z^d$ and
$p\mid d$, all $e_i$ are multiples of $p$. Dividing their
exponents by $p$ gives a $(d/p)$th power up to a $p$th root of
unity, itself a $(d/p)$th power in $F$. Induction gives
$d\mid e_i$ for every $i$. The subgroup of $F^\times/F^{\times d}$
thus has order $d^{h+1}$, giving the assertion by Kummer theory.
\end{proof}

\begin{corollary}\label{cor:residues}
In Theorem~\ref{thm:kummer} suppose $F=\mathbb Q(\mu_d)$.
Prescribe a subset $J$ of the $h+1$ indices. Among rational
primes $\ell\equiv1\bmod d$, the relative natural density for
which $D_i$ is a $d$th power modulo $\ell$ precisely for $i\in J$
equals
\[
                 d^{-|J|}(1-1/d)^{h+1-|J|}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:residues}]
Omit the finitely many primes dividing $d\prod_i D_i$. The radical
field is the splitting field of the binomials over $\mathbb Q$.
The kernel above $F$ acts by all of $\mu_d^{h+1}$ on the chosen
roots, through componentwise multiplication. The congruence on
$\ell$ puts its Frobenius in this kernel. A binomial has a root
modulo $\ell$ precisely when the corresponding multiplier is one,
since Frobenius fixes $\mu_d$. This condition is invariant under
conjugation. The Chebotarev density theorem now gives the ratio
$(d-1)^{h+1-|J|}/d^{h+1}$ by counting the allowed tuples.
\end{proof}

\section{Conclusions}
The index \(n=2\) separates the simultaneous prime-value problem from the higher-index exclusion. For the original quartic left side, exponents sharing a factor with 6 are impossible unconditionally. For each complementary exponent the construction under Hypothesis H predicts infinitely many solutions. Establishing unconditionally even one such infinite family remains open here. Section~\ref{sec:tower} gives a separate unconditional exclusion
at higher indices in the two ranges stated in the abstract.
For the remaining $n\ge3$ the proof uses the separate size and comparison
hypotheses over the two rings, as well as Beal's assertion for
sums of two cubes with odd right side. In the cubic case the trace retains the full dyadic factor while keeping the norm of the root bounded. For the higher powers the conclusion controls prime multiplicities in each factor even when the two exponents differ.

\section{Code and reproducibility}
The results of Section~\ref{sec:tower} and the proofs of
Theorem~\ref{thm:quartic},
Corollary~\ref{cor:powers} and Theorem~\ref{thm:simultaneous}
require no programs. The simultaneous-prime result invokes a prime-value conjecture
for sufficiency only. The computational supplement~\cite{data} is identified by Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
Paths in this section are relative to \path{IV/}. From the
archive root run \texttt{bash run.sh --check IV} with Python
assertions enabled.

\path{check_bounds.py} certifies the cutoffs and counts
the pairs by residue classes. \path{dyadic_powers.cpp} and
\path{dyadic_mixed.cpp} implement the equal and unequal exponent
searches respectively. They make $4\,412\,413\,976$ comparisons
before the coprimality test. The program \path{cube_trace.cpp}
checks the $28$ norm regions for the Eisenstein trace, with
$123\,165\,720$ pairs left after the indicated filters.
\path{check_trace.py} verifies the norm ceilings, counts the
unsieved boxes and tests the sample quartic identities.
\path{trace_crosscheck.cpp} repeats the largest quartic box with
a different polynomial identity and an integer root test. The
$1\,131\,866+40\,571\,292$ quartic pairs provide independent
checks only. The $3\,332$ pairs at $k\ge11$ are optional too by
Proposition~\ref{prop:hand-large}. The remaining $81\,459\,230$
pairs are confined to $k=5,7$.
These
calculations do not test Hypothesis H or the height comparisons.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.

\end{document}